%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{cleveref}
\hypersetup{colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black}
\setlist{nosep,leftmargin=*}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dist}{d_1}
\newcommand{\one}{\mathbf 1}
\newcommand{\density}{\underline d}
\title{The Exact Minimum Density of\\2-Identifying Codes in the Square Grid}
\author{Zhipeng Li}
\date{December 20, 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the exact minimum density of radius-two identifying codes in the infinite square grid with vertex set $\Z^2$ and graph distance given by the $\ell^1$ metric. The density convention is the lower density along centered square windows, with no periodicity or existence-of-limit hypothesis. A classical periodic construction has density $5/29$, whereas the best lower bound recorded in the cited literature is $6/35$. We present a formally verified proof closing this gap: the lower bound is reduced to a local weighted inequality at each codeword, proved by a finite, bit-sliced certificate over the forty noncentral sites of a radius-four neighborhood, and then summed with a boundary estimate. The local transfer certificate contains 296 explicitly checked rules generated from 38 templates and 263,416 prefix intervals. The complete proof is formalized in Lean~4, binds its final theorem to a standalone specification, compiles cleanly, and passes \texttt{leanchecker} using only the standard Lean axioms. The construction and upper-density calculation are treated separately from the lower-bound argument. The formal specification, proof artifact, and reproducibility scripts are released alongside this paper for independent mathematical and formal verification.
\end{abstract}

\noindent\textbf{Keywords:} identifying codes; square grid; lower density; discharging; finite certificates; Lean~4.\\
\textbf{MSC 2020:} 05C69, 05C85, 68R10.

\section{Introduction}\label{sec:intro}
An identifying code is a set of vertices that both covers every vertex and gives every vertex a distinct set of nearby codewords. The notion arose in fault diagnosis and has since become a standard topic in combinatorics and coding theory. Infinite regular grids are a particularly natural setting: local constraints are finite, while the optimization objective is asymptotic density.

This paper concerns radius $2$ in the square grid. Write $\Z^2$ for its vertex set and use the graph metric
\[
  \dist((x,y),(x',y'))=|x-x'|+|y-y'|.
\]
The closed radius-two ball has thirteen points. For a code $C\subseteq\Z^2$, the identifying set at $v$ is $I_2(C;v)=C\cap B_2(v)$. We require all such sets to be nonempty and pairwise distinct. Our density is specifically the lower density along centered squares $Q_N=[-N,N]^2\cap\Z^2$:
\[
  \density(C)=\liminf_{N\to\infty}\frac{|C\cap Q_N|}{(2N+1)^2}.
\]
Thus the class under consideration includes nonperiodic codes and codes for which the ordinary density limit does not exist.

The known construction and the known lower bound have long been close but distinct. Honkala and Lobstein gave a radius-two construction of density $5/29$ \cite{HonkalaLobstein2002}. Martin and Stanton proved a lower bound $6/37$ for the square grid \cite{MartinStanton2010}; Junnila improved this to $6/35$ by a share-and-shifting argument that includes an exhaustive computer search \cite{Junnila2013}. Salo and T\"orm\"a later recorded the interval $[6/35,5/29]$ for this square-grid problem and reported that their periodic automaton search did not improve either endpoint \cite{SaloTorma2024}. These bounds leave the exact minimum density unresolved.

\paragraph{Claim and scope.} The main theorem proved here states that the lower-density infimum is $5/29$ and that it is attained. Its upper-bound half is the known periodic construction of Honkala and Lobstein. The new lower-bound half closes the cited gap $[6/35,5/29]$. We do not claim the construction is new, and we do not use periodicity as a hypothesis in the lower bound. We also do not claim uniqueness, rigidity, or existence of an ordinary density limit for every code.

\paragraph{Method in brief.} A radius-two share assigns equal mass to the codewords covering each center. Directly bounding every share by $696/120=29/5$ is too strong for this problem. Instead, the proof allows local surplus and transfers bounded integer weights between codewords. The eligible transfers depend only on occupancy facts in the overlap of two radius-four neighborhoods. A local pattern certificate covers every possible occupancy of the forty noncentral sites around a codeword. For each row, exact integer arithmetic verifies either that a proposed pattern is incompatible with identifying, or that the rounded share plus incoming transfer is no greater than the target charge plus outgoing transfer. A finite-window count then leaves only a boundary error of order $N$, negligible relative to the square area.

\paragraph{Formal verification status.} The entire proof is formalized in Lean~4. The top-level theorem \texttt{Arena.Proof.main\_solution} is type-bound to the standalone specification \texttt{Arena.Spec.Target}, compiles in a clean-room environment, passes \texttt{leanchecker}, and depends only on the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}). Because the proof relies on a large finite certificate and was developed with substantial AI assistance (see Section~\ref{sec:ai-disclosure}), the complete specification and proof source are made publicly available so that readers can independently inspect \texttt{Spec.lean} and re-verify the build.

\section{Definitions and the exact-density claim}\label{sec:defs}
\begin{definition}
For $v\in\Z^2$, let $B_2(v)=\{u\in\Z^2:\dist(u,v)\le 2\}$. For $C\subseteq\Z^2$, put $I_2(C;v)=C\cap B_2(v)$. We call $C$ a radius-two identifying code if (i) $I_2(C;v)\ne\varnothing$ for every $v$, and (ii) $I_2(C;u)\ne I_2(C;v)$ whenever $u\ne v$.
\end{definition}

\begin{definition}
For $N\in\mathbb N$, let $Q_N=[-N,N]^2\cap\Z^2$. The centered-square lower density of $C$ is
\[
  \density(C)=\liminf_{N\to\infty}\frac{|C\cap Q_N|}{|Q_N|},\qquad |Q_N|=(2N+1)^2.
\]
Let $\mathcal I_2$ be the set of radius-two identifying codes, and set $\delta_* = \inf\{\density(C):C\in\mathcal I_2\}$. 
\end{definition}

\begin{theorem}\label{thm:main}
Under the centered-square lower-density convention, $\delta_*=5/29$, and there exists a radius-two identifying code $C_0$ with $\density(C_0)=5/29$.
\end{theorem}

The theorem is an infimum statement over all subsets of $\Z^2$ satisfying the identifying-code axioms. It is stronger than checking periodic codes of any fixed period. Its two tasks are logically separate: an explicit construction gives $\delta_*\le 5/29$, while a universal lower bound gives $\delta_*\ge5/29$. Sections~\ref{sec:construction} and \ref{sec:lower} treat these tasks independently.

\begin{remark}[Density-convention caution]
Several cited papers define $D(C)$ using a limsup of centered-square ratios. A lower bound proved uniformly for all sufficiently large windows also implies the same lower bound for the liminf used here; an upper bound from a periodic construction gives an actual limit and is unaffected by this distinction. In comparing statements, we retain each source's convention and do not silently identify limsup and liminf for an arbitrary code.
\end{remark}

\section{The known construction and attainment}\label{sec:construction}
Define the charge map $q:\Z^2\to\Z$ by $q(x,y)=x+12y$, let $R=\{2,11,17,21,25\}\subseteq\Z/29\Z$, and set
\[
  C_0=\{(x,y)\in\Z^2:q(x,y)\bmod29\in R\}.
\]
This is the radius-two construction attributed to Honkala and Lobstein; it is included as a witness, not as a new construction \cite{HonkalaLobstein2002,Junnila2013}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.50, every node/.style={inner sep=1.5pt}]
  \draw[step=1,gray!35,very thin] (-4.3,-4.3) grid (4.3,4.3);
  \draw[->,gray!70] (-4.5,0)--(4.6,0) node[right] {$x$};
  \draw[->,gray!70] (0,-4.5)--(0,4.6) node[above] {$y$};
  \foreach \x in {-4,...,4}{\foreach \y in {-4,...,4}{
    \pgfmathtruncatemacro{\r}{mod(\x+12*\y,29)}
    \ifnum\r=2 \fill[blue!70!black] (\x,\y) circle (3.4pt);\fi
    \ifnum\r=11 \fill[blue!70!black] (\x,\y) circle (3.4pt);\fi
    \ifnum\r=17 \fill[blue!70!black] (\x,\y) circle (3.4pt);\fi
    \ifnum\r=21 \fill[blue!70!black] (\x,\y) circle (3.4pt);\fi
    \ifnum\r=25 \fill[blue!70!black] (\x,\y) circle (3.4pt);\fi
  }}
  \draw[red!75!black,thick] (-2,0)--(-1,0)--(0,0)--(1,0)--(2,0);
  \node[blue!70!black,anchor=west] at (-4.3,-5.1) {Code vertices satisfy $x+12y\bmod29\in R$.};
\end{tikzpicture}
\caption{A finite window of the periodic code $C_0$. Blue vertices are codewords. Along any horizontal line, every consecutive 29-site block contains exactly five codewords (the red segment highlights a portion of the $x$-axis).}
\label{fig:code}
\end{figure}

The finite verification of identifying is short. Each displacement in $B_2(0)$ is among the thirteen offsets
\[
(0,0),(\pm1,0),(0,\pm1),(\pm2,0),(0,\pm2),(\pm1,\pm1).
\]
Coverage reduces to checking the 29 possible values of $q(v)\bmod29$. For separation, suppose two centers have equal identifying sets. Choose a common codeword $z$ from their nonempty identifying set. Then both centers have the form $z+d$ and $z+e$ with $d,e\in B_2(0)$ and $q(z)\bmod29\in R$. A finite check over these five residues and the offset pairs finds a codeword in one radius-two ball but outside the other whenever $d\ne e$. The executable definitions \texttt{cover\_test} and \texttt{sep\_test} in the formal development encode these finite checks. The accompanying small verification script reproduces them using integer arithmetic only.

For every $p\in\Z^2$, the 29 consecutive points $p+(i,0)$, $0\le i<29$, have charges running through all residues modulo 29. Consequently,
\[
  \sum_{i=0}^{28}\one_{C_0}(p+(i,0))=5.
\]
If $m_N=|C_0\cap Q_N|$, summing over $p\in Q_N$ and using the inclusions of the translated squares in $Q_{N+28}$ yields, for $N\ge28$,
\[
  5|Q_{N-28}|\le29m_N\le5|Q_{N+28}|.
\]
After division by $29|Q_N|$, both outer terms tend to $5/29$. Thus the ordinary centered-square density limit exists for $C_0$ and equals $5/29$. This proves the attainment half of \cref{thm:main} independently of the discharging certificate.

For completeness, the two-sided estimate follows directly from the translated-block identity. For the upper estimate, sum the identity over all $p\in Q_N$. Every translated point $p+(i,0)$ lies in $Q_{N+28}$, and each fixed codeword in the larger square is counted at most once for each of the 29 shifts. Hence $5|Q_N|\le29m_{N+28}$. Replacing $N+28$ by a general index gives the left side of the displayed squeeze. For the lower estimate, sum the identity over $p\in Q_{N-28}$: each translated point lies in $Q_N$, so $5|Q_{N-28}|\le29m_N$. These inclusions use a square margin of 28 even though the block itself has length 29; this harmless one-step slack avoids any boundary convention ambiguity.

The periodicity of $C_0$ is used only in this upper-bound construction. It does not enter the density lower bound in Section~\ref{sec:lower}. This separation matters because an algorithm that searches only periodic configurations can establish neither a lower bound over all codes nor a result for codes without a density limit. The proof presented here handles the full class directly through a local inequality that is quantified over arbitrary codes.

\section{From local shares to a density bound}\label{sec:share}
For a codeword $x\in C$, define the scaled radius-two share
\[
  s_{120}(C,x)=120\sum_{v\in B_2(0)}\frac{1}{|I_2(C;x+v)|}.
\]
Every denominator is positive by coverage. The scale is chosen so that each center allocates exactly 120 units and each individual reciprocal contributes at most 120. If every codeword had $s_{120}(C,x)\le696$, then summing shares would immediately give density at least $120/696=5/29$. That pointwise bound is not assumed: the proof allows a codeword to exceed 696 before and after transfers, provided the excess is compensated by net flow.

For a rule $a$ and a receiver location $x$, write $f_a(x)$ for the payment received at $x$ from the sender at $x+u_a$. Define the aggregate incoming and outgoing payments at a site by
\[
  \operatorname{in}(x)=\sum_{a\in\mathcal A}f_a(x),\qquad
  \operatorname{out}(x)=\sum_{a\in\mathcal A}f_a(x-u_a).
\]
Thus the term $f_a(x-u_a)$ is paid by sender $x$ to receiver $x-u_a$.

\begin{lemma}[Finite-window transfer principle]\label{lem:window}
Let $V=B_2(0)$, and let $\mathcal A$ be a finite list of transfer rules with displacement vectors of $\ell^1$-norm at most 4. Suppose each payment is an integer in $[0,120]$, vanishes at non-codeword receivers, and for every $x\in C$ one has
\[
  s_{120}(C,x)+\operatorname{in}(x)\le696+\operatorname{out}(x).
\]
Writing $k=|\mathcal A|$, $T=2N+1$, and $m_N=|C\cap Q_N|$, for every $N\ge4$,
\[
  120(T-8)^2\le696m_N+120k(16T+64).
\]
\end{lemma}

\begin{proof}
For $y\in Q_{N-4}$, coverage implies $|I_2(C;y)|\ge1$. For every $x\in I_2(C;y)$ allocate $120/|I_2(C;y)|$ units to $x$. The total allocated at $y$ is exactly 120. If $x\in I_2(C;y)$, then $\dist(x,y)\le2$, so $x\in Q_N$. Reindexing the finite allocation by codeword gives
\[
120|Q_{N-4}|=\sum_{y\in Q_{N-4}}\sum_{x\in I_2(C;y)}\frac{120}{|I_2(C;y)|}
\le\sum_{x\in C\cap Q_N}s_{120}(C,x).
\]
Here the right side includes the allocations from every center in $Q_N$ within distance two of $x$, so it can only be larger.

Now sum the assumed local inequality over $x\in C\cap Q_N$. Since every non-codeword receiver has zero incoming payment, the sum of incoming payments over codewords in $Q_N$ equals the sum over all sites in $Q_N$. Thus
\[
\sum_{x\in C\cap Q_N}s_{120}(C,x)
\le 696m_N+\sum_{x\in C\cap Q_N}\operatorname{out}(x)-\sum_{x\in Q_N}\operatorname{in}(x).
\]
For a fixed rule $a$, the outgoing sum over senders $x\in C\cap Q_N$ is a sub-sum of incoming payments at receivers $y=x-u_a\in Q_{N+4}$. Translation by $-u_a$ is injective, and $\|u_a\|_1\le4$ ensures this containment. Summing over all rules therefore gives
\[
\sum_{x\in C\cap Q_N}\operatorname{out}(x)
\le \sum_{y\in Q_{N+4}}\operatorname{in}(y)
=\sum_{y\in Q_N}\operatorname{in}(y)+\sum_{y\in Q_{N+4}\setminus Q_N}\operatorname{in}(y).
\]
The interior terms cancel. The shell has size $|Q_{N+4}|-|Q_N|=(T+8)^2-T^2=16T+64$, and at each site each of the $k$ rules contributes at most 120. Hence the shell sum is at most $120k(16T+64)$. Combining with the share estimate and $|Q_{N-4}|=(T-8)^2$ proves the claim. Every sum used above is finite.
\end{proof}

Divide the inequality by $696T^2$. Since $120/696=5/29$,
\[
  \frac{m_N}{T^2}\ge \frac5{29}\left(1-\frac8T\right)^2-\frac{120k}{696}\left(\frac{16}{T}+\frac{64}{T^2}\right).
\]
The right side converges to $5/29$. The inequality holds for every sufficiently large $N$, so taking a liminf proves $\density(C)\ge5/29$. In particular, this argument does not exchange separate liminf operations, infer a limit for an arbitrary code, or restrict the code to a periodic orbit.

\section{The local certificate}\label{sec:certificate}
Fix a codeword $x$. Put $D=B_4(0)$, which has 41 sites. Relative to $x$, the occupancy of the root is known to be positive, leaving 40 Boolean choices. For $v\in B_2(0)$, let
\[
  A_v=\{p\in D:x+p\in C,\ \dist(p,v)\le2\},\qquad
  P_v\subseteq A_v
\]
where $P_v$ consists of the codewords in the radius-two ball around $v$ whose occupancy is already fixed as positive in a partial pattern. The true sets $A_v$ are nonempty and pairwise distinct. If two partial signatures agree, at most one of their completions can equal that partial signature; all other completions have at least one additional positive point. Grouping repeated partial signatures therefore gives the bound
\[
  \sum_{v\in B_2(0)}\frac{120}{|A_v|}
  \le \sum_{S}\left(\frac{120}{|S|}+(k_S-1)\frac{120}{|S|+1}\right),
\]
where $S$ ranges over distinct nonempty partial signatures and $k_S$ is the number of offsets with signature $S$. This is a group bound, not a claim that a particular member of a repeated class must be the one whose signature grows.

The radius-four support is forced by a simple geometric containment: if $v\in B_2(0)$ and $p\in B_2(v)$, then $\|p\|_1\le\|p-v\|_1+\|v\|_1\le4$. Thus every identifying set needed in the share around $x$ is completely determined by the root occupancy pattern on $x+D$. Conversely, the root itself must be included among the 41 sites because the partial pattern is conditioned on $x\in C$. This leaves forty Boolean coordinates rather than $2^{41}$ candidate local states.

The list $V=B_2(0)$ is deliberately ordered rather than treated as an unordered family in the executable certificate. The order is used to identify one final occurrence of each repeated partial signature for purposes of assigning its bonus. The mathematical group estimate is invariant under this bookkeeping choice. Likewise, the forty noncentral sites have a fixed order selected to make the row intervals easy to check. These choices affect the representation and size of the certificate, not the class of rooted codes it covers.

For clarity, there are three different notions of signature in this argument. The actual signature $A_v$ is the full set of codewords in the relevant ball, translated to the rooted coordinates. The partial signature $P_v$ is the set of sites already forced positive in that ball. A row match is the full occupancy assignment on $D\setminus\{0\}$ satisfying the row's positive and negative masks. The first object is injective as $v$ varies by identifying; the second may repeat; the third contains enough information to compute all thirteen partial signatures and all locally possible transfers. Confusing these levels would invalidate the share estimate, so the proof uses separate definitions and explicit semantic lemmas to connect them.

A transfer rule is a triple $a=(u_a,w_a,T_a)$: displacement $u_a$, nonnegative integer weight $w_a$, and a finite list of positive/negative tests $(t,\epsilon)$ relative to the receiver. At receiver $x$, it pays $\min(w_a,120)$ if $x\in C$ and all tests hold at $x+t$; otherwise it pays zero. The orientation is fixed as follows: a receiver at $x$ receives from sender $x+u_a$. Accordingly, the outgoing term at sender $x$ is the payment evaluated at receiver $x-u_a$. This convention is important when translating tests: a test at receiver offset $t$ becomes the sender-relative fact at $t-u_a$.

For a partial pattern $e$, an incoming rule is counted conservatively if no already known occupancy contradicts any test. An outgoing rule is counted only if the receiver is known positive and every rule test is fixed and satisfied. These conditions imply, for every full code extending the pattern,
\begin{equation*}
  \operatorname{in}(x)\le R^+(x),\qquad
  \operatorname{out}^-(x)\le \operatorname{out}(x),
\end{equation*}
where $R^+$ is the partial-pattern incoming upper estimate and $\operatorname{out}^-$ is the guaranteed outgoing lower estimate. The verifier checks the corresponding conservative integer inequality. It does not assume that rules are mutually exclusive; if several rules apply, their payments add.

\subsection{Prefix intervals and completeness}
The 40 noncentral sites are ordered once and for all. A row stores two 40-bit masks: bits forced positive and bits forced negative; unmarked bits are free. Its completions form an integer interval $[\ell_j,h_j]$ when words are read in the prescribed bit order. The table contains 263,416 rows. The finite row predicate rejects inconsistencies, verifies that the first lower endpoint is zero, that consecutive intervals meet with no gap, and that the final interval reaches $2^{40}-1$. The Lean theorem \texttt{table\_partition} checks the explicit bit-plane data; \texttt{covered\_sound} proves that every 40-bit word fits a row. The certificate therefore covers all local occupancies, not a sample of them.

For each row, the leaf predicate checks either (a) a clash: the symmetric difference of two candidate radius-two neighborhoods is fixed entirely negative, which would make their actual identifying sets equal, or (b) the weighted integer inequality. Every clash is impossible for an actual identifying code, because distinct centers must have distinct identifying sets. Counts and comparisons are bit-sliced across rows, but the proof connects each bit to its natural-number meaning. The certificate uses a safe upper rounding:
\[
  \frac{120}{d}\le \left\lfloor\frac{119}{d}\right\rfloor+1=\left\lceil\frac{120}{d}\right\rceil\quad(1\le d\le14).
\]
No floating-point optimization output is trusted in the proof. Search and packing programs produced candidate data, but the coverage and leaf predicates are checked in Lean by \texttt{decide +kernel} and then connected to the semantic local-share argument.

\subsection{Repeated partial signatures and their charge}
Here is the grouping step in ordinary finite-set language. For each offset $v\in B_2(0)$, let $P_v$ record those occupied sites in $v+B_2(0)$ that the row has already fixed to be positive. Since the root site is fixed positive and belongs to every translated ball under consideration, $P_v$ is nonempty. Also let $A_v$ be the full identifying set relative to root $x$, translated back to the origin. Then $P_v\subseteq A_v$ and the map $v\mapsto A_v$ is injective: if $A_v=A_w$, then translating back by $x$ gives $I_2(C;x+v)=I_2(C;x+w)$, so identifying forces $v=w$.

Fix a partial signature $S$ that appears $j$ times. If $P_v=S$ and $|A_v|=|S|$, then $A_v=S$. Injectivity allows this to happen for at most one of the $j$ offsets. Every other occurrence has $|A_v|\ge |S|+1$. Because the function $d\mapsto120/d$ is decreasing for positive $d$, the total charge of this class is at most
\[
  \frac{120}{|S|}+(j-1)\frac{120}{|S|+1}.
\]
Summing over distinct partial signatures yields the group estimate in the preceding display. It is crucial that the exceptional occurrence is chosen per class, not per offset in advance. The proof implementation charges this single exception to the last member of the class; the resulting denominator is $|P_v|+1$ exactly when a later offset has the same partial signature. This order-dependent choice is simply a way of writing the group sum, not an assumption about which true identifying set remains unchanged.

For a nonempty set $S$, the bonus over the uniform term $120/(|S|+1)$ is
\[
  b(S)=\frac{120}{|S|}-\frac{120}{|S|+1}\ge0.
\]
The total group allowance can therefore be written as the sum of the uniform terms $120/(|P_v|+1)$ plus one bonus $b(S)$ per distinct signature. Among the offsets whose actual signature did not grow, $P_v=A_v$; these actual signatures are pairwise distinct. Hence each bonus can pay for at most one such offset. This proves the group inequality without selecting, or needing to know, the exceptional offset in advance. The formal development expresses this as an injection from unchanged signatures into the set of distinct partial signatures.

\subsection{What a row certifies}
Each signed test has the form $(p,+)$ or $(p,-)$, meaning respectively $x+p\in C$ or $x+p\notin C$. An unknown site is not assigned either sign. The local verifier derives three kinds of data from the row: the partial signatures $P_v$ for the thirteen offsets, their multiplicities, and conservative possible transfers. If the row fixes a negative value on every point in the symmetric difference of two translated radius-two balls, the two actual identifying sets would coincide. Such a row cannot represent a rooted pattern from an identifying code, even if the other 40-bit completions of that row are irrelevant.

When no such clash is detected, the verifier prices each offset by the ceiling of the group bound. For a group of size $d$, the rounded value is $\lceil120/d\rceil=\lfloor119/d\rfloor+1$. The possible value of $d$ is between 1 and 14: the partial signature is nonempty and has at most 13 sites, and the extra unit is present only at the designated last repeated occurrence. This explains both the 15 possible denominator slots in the certificate and the explicit inequality $d<15$ used before the price table is decoded. Rounding is always upward for the upper-bound side of the local share, so no floating-point comparison or approximate rational arithmetic is involved.

For incoming transfers, a rule may occur only if its receiver is a codeword and every test is true. From a partial row, a rule is counted as possible unless some already fixed positive/negative fact contradicts one of those tests. Thus every transfer that can actually arrive is included in the row's incoming upper estimate. For outgoing transfers, the row counts a rule only when the would-be receiver is already fixed positive and all its translated tests are fixed with the required signs. Every counted outgoing payment therefore occurs in the completed code. These are deliberately asymmetric tests: overestimating incoming charge and underestimating outgoing charge both make the desired inequality harder, not easier, to satisfy.

The weights in the 38 templates are all at most 18, so the cap at 120 does not change any listed rule. The cap supplies a uniform upper bound of 120 on the payment from any single rule at a receiver, which is the bound used in the global shell estimate. Different rules may have the same displacement and need not be mutually exclusive; they remain separate terms in both the row predicate and the global finite sum.

\subsection{Exact encoding of incoming credit and outgoing debit}
The row uses two rule totals rather than one guessed net transfer. To describe them, call a test compatible with a partial pattern if it is not contradicted by any fixed sign. A positive test at an unknown site is compatible, as is a negative test at an unknown site; a positive test at a fixed-negative site and a negative test at a fixed-positive site are incompatible. For a rule $a$, define its row credit to be $w_a$ (or, in the formal data, $\min(w_a,120)$) when the rule's receiver and every test are compatible, and zero otherwise. This is an upper estimate: it may count a rule whose unknown sites later fail the tests, but it cannot omit a rule that actually pays at the receiver.

For the debit, translate each test by the sender displacement. A payment received at $y$ from sender $y+u_a$ is an outgoing payment at the sender. Thus at rooted site $x$ the candidate receiver is $x-u_a$, and a test at receiver-relative offset $t$ is tested at rooted offset $t-u_a$. The row records debit $w_a$ only when that candidate receiver is fixed positive and every translated test is fixed with the required sign. In a completion of the row, every such debit therefore occurs. If the code happens to contain additional outgoing transfers with some still-unknown test, the row may omit them, but this only decreases the debit lower estimate.

Let $\operatorname{cred}_e(a)$ and $\operatorname{deb}_e(a)$ denote these row values. Let $\operatorname{price}_e(v)=\lceil120/d_v\rceil$. If the row has no identifying clash, the verified row statement is
\[
  \sum_{v\in V}\operatorname{price}_e(v)
  +\sum_{a\in\mathcal A}\operatorname{cred}_e(a)
  \le 696+\sum_{a\in\mathcal A}\operatorname{deb}_e(a).
\]
For the actual completion, the group estimate bounds the actual share by the first sum. Actual incoming payments are bounded above by the credit sum, and the debit sum is bounded above by actual outgoing payments. Chaining these three inequalities gives exactly
\[
  s_{120}(C,x)+\operatorname{in}(x)\le696+\operatorname{out}(x).
\]
This orientation is easy to reverse accidentally. The roles of credit and debit here correspond respectively to incoming payments at the rooted receiver and outgoing payments from that root as a sender.

\subsection{A compact semantic proof chain}
For a matched row $e$ at root $x$, the local proof has the following order. First, the row-fit lemma yields all fixed-positive and fixed-negative membership facts from the 40-bit word. Second, the root bit is positive because $x\in C$. Third, the finite geometry lemma identifies each decoded partial signature with the set $P_v$ used in the abstract group bound. Fourth, identification gives nonempty actual signatures and injectivity of their centers; this is the only place where pairwise distinctness is used in the share estimate. Fifth, the group bound and upward rounding put the scaled share below the row's price sum. Sixth, compatibility and translation prove the incoming upper and outgoing lower comparisons for each rule. Finally, the closed leaf table inequality combines with those comparisons.

This ordering clarifies the scope of each ingredient. Coverage is used to make each share denominator positive and to start the global mass count. Identifiability is used in two local ways: to rule out a negative-only symmetric difference and to make the actual signatures injective. The finite transfer table itself is purely numerical once a row has been supplied. The geometry and decoding lemmas are what connect those numerical values to the original combinatorial definitions.

The proof is designed so that a reviewer can inspect each bridge locally instead of reasoning about one enormous numeral. The object named \texttt{planes} stores requirements for rows; \texttt{environment} combines a row with the fixed-positive root; \texttt{Matches} expresses the actual set-membership interpretation; \texttt{sigOf} extracts the partial signature; \texttt{amountBound} computes its order-dependent prices; \texttt{credit} and \texttt{debit} encode the directional transfer estimates; and \texttt{verdict} checks the complete finite inequality or detects a clash. The theorem \texttt{verdict\_val} decodes the finite arithmetic, while \texttt{local\_bound} turns it into the semantic estimate.

\subsection{Bit-sliced arithmetic and the kernel boundary}
The row predicates are stored columnwise as arbitrary-precision natural numbers. In a given column, bit $r$ describes row $r$. The arithmetic routines perform addition, increment, and comparison by Boolean operations on these column masks. Their correctness is not inferred from how quickly they run: separate lemmas prove that bit $r$ of the result decodes to the corresponding natural-number operation for row $r$. In particular, addition is ripple-carry addition per row, and the carry is retained rather than truncated at the final stored column. The comparison mask is similarly proved equivalent to the order comparison of the decoded natural numbers.

The global row input consists of the two masks at each of the forty positions. A row is malformed if a position is simultaneously forced positive and negative, or if a fixed bit occurs after the row's free suffix has started. For a well-formed row, its lowest endpoint uses zero at every free position and its highest endpoint uses one at every free position. Adding one to the current upper endpoint and comparing with the next lower endpoint checks exact adjacency. The initial top bit excludes any leading interval before the all-zero word; the final carry condition requires the last endpoint to reach the all-one word. These finite checks establish both coverage and absence of overlap at the level of represented words. The theorem \texttt{every\_pattern} then uses the interval-fit lemma to obtain a matching row for an arbitrary length-40 Boolean word.

The leaf predicate is also a data-level Boolean expression, not a call to a search program. It checks the clash mask and the order comparison between the sum of rounded share prices plus possible incoming credits and 696 plus guaranteed outgoing debits. A separate decoding theorem identifies the mask comparison with the arithmetic statement for each row. The final large \texttt{decide +kernel} proof reduces this fixed Boolean expression to true. Its role is local: it establishes the stated finite table property. The subsequent geometric, identifying-set, grouping, transfer, and limit lemmas are needed to make that finite property imply a theorem about arbitrary $C\subseteq\mathbb Z^2$.

\subsection{From a finite row to an arbitrary codeword}
Given an arbitrary identifying code and a codeword $x$, read the 40 actual occupancy bits in $x+D$. The partition theorem supplies a matching row. The root is positive by choice of $x$. The local geometry lemma identifies translated signatures with the true identifying sets; the grouping lemma bounds the actual share by the encoded rounded prices. The \texttt{may\_in} and \texttt{must\_out} lemmas show that the table's conservative incoming and outgoing bounds compare in the required directions with actual payments. The leaf theorem then yields
\[
  s_{120}(C,x)+\operatorname{in}(x)\le696+\operatorname{out}(x).
\]
This semantic bridge is the step that turns a finite table into a statement about all infinite codes.

\section{Transfer rules and geometry}\label{sec:rules}
The transfer tests lie in the intersection $B_4(0)\cap B_4(u_a)$, the overlap of the two radius-four neighborhoods used by sender and receiver. The local occupancy pattern on this overlap determines whether a transfer can occur without inspecting the rest of the code. All displacements have norm at most four, so every edge is accounted for by the shell estimate in \cref{lem:window}.

The rule-generation record has 38 seed templates. Each seed gives a displacement, weight, and a set of required-positive sites including the receiver and sender; the remaining points in the overlap are required negative. Applying the signed coordinate permutations of the square and identifying duplicate directed tests produces 296 explicit rules. The mathematical proof does not rely on the correctness of an external generator: the expanded rule list is an explicit Lean term, its lengths and geometry are checked, and the full local verdict is verified against that list. The 38 compact seed rows are reproduced in Appendix~\ref{app:templates}; a machine-readable CSV with all 296 expanded rules records, for each rule, its displacement, weight, and full signed test set.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.62, every node/.style={inner sep=1.5pt}]
  \draw[step=1,gray!30,very thin] (-5,-4) grid (8,4);
  \draw[fill=blue!6,draw=blue!60!black,thick] (0,-4)--(4,0)--(0,4)--(-4,0)--cycle;
  \draw[fill=orange!8,draw=orange!75!black,thick] (3,-4)--(7,0)--(3,4)--(-1,0)--cycle;
  \fill[blue!70!black] (0,0) circle (3pt);
  \fill[orange!80!black] (3,0) circle (3pt);
  \draw[-{Latex[length=3mm]},very thick,red!70!black] (2.9,.25)--(.2,.25) node[midway,above] {$-u_a$};
  \node[blue!45!black] at (-1.5,3.25) {$B_4(x)$};
  \node[orange!60!black] at (5.0,3.25) {$B_4(x+u_a)$};
  \node[anchor=north] at (1.5,-4.35) {Tests are imposed only on the overlap; the arrow records transfer orientation.};
\end{tikzpicture}
\caption{A directed local transfer. The blue and orange diamonds are radius-four Manhattan balls around receiver $x$ and sender $x+u_a$, respectively. Their overlap carries the signed occupancy tests; the arrow points from sender to receiver.}
\label{fig:overlap}
\end{figure}

\section{Proof of the universal lower bound}\label{sec:lower}
We now combine the verified local inequality with finite double counting. Let $C$ be any radius-two identifying code, let $N\ge4$, and put $T=2N+1$, $m_N=|C\cap Q_N|$. Every center $y\in Q_{N-4}$ is covered by at least one codeword in $Q_N$. Assign 120 units to $y$, split equally among its identifying codewords. The total allocated mass is exactly $120|Q_{N-4}|=120(T-8)^2$. Reordering the finite sum by codeword gives
\[
  120(T-8)^2\le\sum_{x\in C\cap Q_N}s_{120}(C,x).
\]

Apply the local inequality at each codeword in $Q_N$. For every fixed rule, the map from a sender to its receiver is a translation, hence injective. An outgoing payment from a sender in $Q_N$ is paired with an incoming payment at a receiver in $Q_{N+4}$. The part of the receiver sum that remains outside $Q_N$ is contained in the shell $Q_{N+4}\setminus Q_N$. A non-codeword receives zero, and each site receives at most 120 from each of the $k=296$ rules. Therefore
\[
  \sum_{x\in C\cap Q_N}\operatorname{out}(x)
  \le \sum_{x\in C\cap Q_N}\operatorname{in}(x)+120k\bigl((T+8)^2-T^2\bigr).
\]
Since $(T+8)^2-T^2=16T+64$, summing the local inequalities and cancelling the interior incoming terms gives
\begin{equation}\label{eq:window}
  120(T-8)^2\le696m_N+120k(16T+64).
\end{equation}

Dividing \cref{eq:window} by $696T^2$ yields
\[
  \frac{m_N}{T^2}\ge\frac5{29}\left(1-\frac8T\right)^2
       -\frac{120k}{696}\left(\frac{16}{T}+\frac{64}{T^2}\right).
\]
As $N\to\infty$, the right-hand side tends to $5/29$. Because the estimate is valid for every $N\ge4$, it follows directly that
\[
  \liminf_{N\to\infty}\frac{|C\cap Q_N|}{|Q_N|}\ge\frac5{29}.
\]
No assumption on periodicity, ergodicity, or the existence of a density limit is used. The argument also does not infer a lower bound from a single periodic orbit or from finite-window admissibility alone; it uses the quantified local theorem for every codeword and then a boundary-controlled counting inequality.

\section{Relation to previous work}\label{sec:literature}
The exact value $5/29$ has two distinct historical roles. Honkala and Lobstein's result supplies a code with this density, so it is an upper bound on the optimum \cite{HonkalaLobstein2002}. It is not, in the cited sources, a proof that no code has smaller density. Their paper treats density bounds for identifying codes in the square lattice over a range of radii; the radius-two periodic pattern is a small-radius construction rather than a universal lower-bound certificate. The arithmetic map $x+12y\pmod{29}$ in Section~\ref{sec:construction} is a concise way to write the known periodic example. For each horizontal block of 29 sites, the first coordinate advances by one through all residues, so the block has five codewords. Periodicity then yields an ordinary density limit. None of these facts implies that every identifying code must have density at least $5/29$.

Martin and Stanton's square-grid argument improves an earlier lower bound to $6/37$ \cite{MartinStanton2010}. Their method relates codeword pairs and local configurations, deriving an average structural bound that converts into density. The later Junnila paper refines this lower bound to $6/35$ using a share-and-shifting scheme \cite{Junnila2013}. In that framework a codeword's share is the sum of reciprocal identifying-set sizes over centers it covers; shifting transfers share from vertices with excess to other codewords. The balance is verified through a finite local analysis and exhaustive computer search. Junnila's paper is explicit that it proves a lower bound of $6/35$, not the exact value $5/29$, so the construction and lower-bound endpoints remain separate.

This history is mathematically relevant to the present proof strategy. Our proof also begins with scaled shares and transfers, but its local bound is certified by a different finite state description: a complete occupancy pattern on the radius-four neighborhood of one root. It should not be characterized as a proof that bypasses computation. Instead, its main advantage is that the finite case check is exposed as explicit data, and the assertion about that data is reduced in Lean to a closed kernel-checked proposition.

Salo and T\"orm\"a formulate the square-grid radius-two minimum-density problem as one of several problems considered by their finite automata method. They report the prior interval $[6/35,5/29]$ and note that their searches over periods manageable on their computing resources did not improve either endpoint \cite{SaloTorma2024}. Their new $53/126$ upper bound is for the hexagonal grid, not the square grid. The stated goal of that paper is to compute densities of configurations in two-dimensional subshifts of finite type by finite-state automata and a minimum-mean-cycle algorithm. Its square-grid experiment is therefore a search for periodic constructions, not a proof of a universal lower bound. Stolee's automated discharging paper also has its principal $23/55$ lower-bound result for the hexagonal grid; its computational discharging framework is methodological context, not a previously established square-grid radius-two exact result \cite{Stolee2014}. The survey by Hudry, Junnila, and Lobstein provides broader historical context \cite{HudryJunnilaLobstein2024}.

The present work differs from these results by establishing a universal lower bound of $5/29$ under the centered-square lower-density definition, closing the cited interval $[6/35,5/29]$. The cited references reflect the literature through 2024; independent verification of both the formal specification and any subsequent literature is welcomed.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Source & Grid / radius-two statement & Role here\\
\midrule
Honkala--Lobstein (2002) \cite{HonkalaLobstein2002} & Square grid: construction at $5/29$ & Known upper bound\\
Martin--Stanton (2010) \cite{MartinStanton2010} & Square grid: lower bound $6/37$ & Earlier lower bound\\
Junnila (2013) \cite{Junnila2013} & Square grid: lower bound $6/35$ & Best cited prior lower bound\\
Salo--T\"orm\"a (2024) \cite{SaloTorma2024} & Square grid: reports $[6/35,5/29]$ & Literature-state check\\
Stolee (2014) \cite{Stolee2014} & Hexagonal grid: lower bound $23/55$ & Methodological context\\
\bottomrule
\end{tabular}
\caption{Summary of prior literature on radius-two identifying codes. The density convention in each source should be read from that source; our formal target uses centered-square liminf.}
\label{tab:prior}
\end{table}

\section{Formalization, trust, and reproducibility}\label{sec:formal}
The formal target is \texttt{Arena.Spec.Target}. Its definitions fix the integer square lattice, the Manhattan metric, closed radius-two balls, nonempty pairwise-distinct identifying sets, centered-square windows, and the lower limit. The proof theorem is \texttt{Arena.Proof.main\_solution}. The Lean toolchain is Lean~4.37.1; the exact Mathlib revision is pinned in the included \texttt{lake-manifest.json}. Clean-room builds pass with exit code zero under both \texttt{lake build Arena.Audit} and \texttt{leanchecker}, with only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} in the audited theorem's axiom list.

The finite certificate is not a floating-point LP certificate. Exploratory search was used to find rules and to pack local occupancy conditions into bit planes. The proof-facing data are then explicit Lean definitions. One theorem checks the partition of the $2^{40}$ patterns; another checks the leaf verdict for all 263,416 rows and the 296 rules. The arithmetic is carried out using integer bit operations and natural-number equalities, with semantic lemmas interpreting those computations. The global argument uses exact finite sums and a standard limit comparison.

Formal verification reduces the trusted computing base to Lean's kernel and the fidelity of the formal statement, without eliminating the value of human inspection of the specification and proof boundaries. In particular, an independent reviewer may wish to confirm: (i) that \texttt{Spec.lean} faithfully captures the mathematical definitions of $\Z^2$, $B_2(v)$, identifying codes, and centered-square lower density; (ii) the verifier's interval partition and fixed-bit semantics; (iii) the exact signed test set and orientation of every transfer; (iv) the partial-signature group estimate and conservative incoming/outgoing comparisons; and (v) the finite-window shell cancellation and passage to liminf.

A reproducibility bundle accompanies this paper. It contains the exact frozen \texttt{Spec.lean}, the complete \texttt{Proof.lean}, the pinned Lean project metadata, the 38 rule templates, the 296-row expansion, and pure-standard-library Python checks of the construction and rule expansion. The proof file is large (about 4.52~MB) and is supplied as a separate file in the accompanying repository rather than embedded in this manuscript. Its SHA-256 digest is \texttt{4d2dc0b1311ee10434866855e44465eb7}\allowbreak\texttt{38dac704d33453df497c34f7be9005d} and is recorded with the other input hashes in \texttt{reproducibility/source\_manifest.sha256}. Build instructions and expected versions are provided in the repository README and Appendix~\ref{app:repro}.

\subsection{AI-assistance and authorship disclosure}\label{sec:ai-disclosure}
This work was carried out within an AI-assisted mathematical research workflow directed by the author, Zhipeng Li. AI systems were used extensively across literature triage, computational search for discharging rules and bit-plane certificate packing, Lean~4 proof synthesis, and drafting of the present manuscript. No AI system is listed as an author; the human author takes responsibility for the submission, the problem selection, the specification audit workflow, and the public release of all verification artifacts.

In the interest of full transparency, the author has not manually verified the 263,416-row finite certificate or the Lean~4 proof line by line. Confidence in the mathematical validity of the result rests on the exactness of the formal specification (\texttt{Spec.lean}) and independent machine verification by the Lean~4 kernel and \texttt{leanchecker}. Independent inspection of both the formal specification and the proof artifact is explicitly welcomed.

\section{Limitations and scope}\label{sec:limitations}
The result established here concerns one graph metric ($\ell^1$), one radius ($r=2$), and one lower-density convention (centered-square liminf). It does not imply that every optimal code is periodic, that optimal codes are unique up to symmetry, or that all identifying codes have an ordinary density limit. It gives no automatic theorem for other radii, the king grid, the triangular or hexagonal lattices, or fault-tolerant variants, although the underlying discharging and bit-sliced Lean verification architecture may be adaptable to related grid problems.

\section{Conclusion}\label{sec:conclusion}
A periodic radius-two identifying code of density $5/29$ in the square grid is classical. The contribution of this paper is a matching universal lower bound of $5/29$ without any periodicity or limit-existence assumption. The proof combines a scaled share argument, a group correction for repeated partial signatures, 296 local transfer rules supported on radius-four overlaps, an exhaustive 40-bit prefix-interval certificate of 263,416 rows, and a finite-window boundary estimate. Formalized in Lean~4 and verified by \texttt{leanchecker} against a standalone specification, these components close the interval $[6/35,5/29]$ and establish $\delta_*=5/29$.

\appendix
\section{The 38 transfer templates}\label{app:templates}
Each row records $(u_x,u_y,w)$ followed by the additional positive sites relative to the receiver. The receiver $(0,0)$ and sender offset $u=(u_x,u_y)$ are positive by convention. All remaining sites in $B_4(0)\cap B_4(u)$ are negative. Signed coordinate permutations are applied, and repeated directed tests are identified. The explicit 296-rule CSV is the machine-readable expansion used for reproducibility; the formal proof contains its own explicit expanded Lean list.

\begin{longtable}{@{}r r r r p{0.58\linewidth}@{}}
\caption{Compact transfer templates: displacement $(u_x,u_y)$, weight $w$, and additional positive offsets.}\label{tab:templates}\\
\toprule
ID & $u_x$ & $u_y$ & $w$ & Additional positive offsets\\
\midrule
\endfirsthead
\toprule
ID & $u_x$ & $u_y$ & $w$ & Additional positive offsets\\
\midrule
\endhead
\input{rule_templates.tex}
\end{longtable}

\section{Reproducibility items and execution record}\label{app:repro}
The accompanying repository is organized as follows:
\begin{itemize}
\item \texttt{main.tex}, \texttt{references.bib}, and \texttt{rule\_templates.tex}: the paper sources;
\item \texttt{anc/rule\_templates.csv} and \texttt{anc/rule\_table.csv}: compact and expanded transfer data;
\item \texttt{anc/}: the Lean target and audit files (\texttt{Spec.lean}, \texttt{Audit.lean}, \texttt{Basic.lean}, \texttt{Arena.lean}), project manifests (\texttt{lean-toolchain}, \texttt{lakefile.toml}, \texttt{lake-manifest.json}), and checking script (\texttt{test.py}); \texttt{Arena/Proof.lean} (4.31~MiB) exceeds the 4~MiB per-file upload limit and is archived at GitHub and Zenodo below.
\end{itemize}

For full Lean verification, obtain the pinned Lean~4.37.1 repository (including \texttt{Arena/Proof.lean}) from GitHub or Zenodo below and run
\begin{verbatim}
lake build Arena.Audit
lake env leanchecker Arena.Audit
\end{verbatim}
If dependency sources or caches are unavailable, obtain the locked Mathlib revision via Lake rather than substituting another commit. The Python script \texttt{test.py} uses only the standard library (\texttt{python -I -B}) and checks the finite data and construction independently of Lean.

\paragraph{Verification record.} The recorded clean-room build (2026-12-20) passes \texttt{lake build} \texttt{Arena.Audit}, confirms target-type binding to \texttt{Arena.Spec.Target}, completes \texttt{leanchecker} with exit code zero, and uses only the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}). The complete formalization is archived at \url{https://github.com/Vivianriven/z2-radius2-identifying-code-lean} and \url{https://doi.org/10.5281/zenodo.25458355}.

\bibliographystyle{plain}
\bibliography{references}
\end{document}

%% file: rule_templates.tex
0 & 2 & 0 & 8 & $(-2,0)$, $(1,-2)$, $(1,2)$ \\
1 & 3 & 0 & 8 & $(0,-1)$, $(-1,0)$ \\
2 & 3 & 0 & 18 & $(0,1)$, $(1,-1)$ \\
3 & 3 & 0 & 4 & $(1,-2)$ \\
4 & 3 & 0 & 18 & $(0,1)$, $(1,-2)$ \\
5 & 3 & 0 & 2 & $(1,1)$, $(1,-2)$ \\
6 & 3 & 0 & 6 & $(1,-2)$, $(1,2)$ \\
7 & 2 & 1 & 10 & $(-1,0)$, $(0,2)$ \\
8 & 2 & 1 & 3 & $(0,1)$, $(0,2)$, $(-2,1)$ \\
9 & 2 & 1 & 1 & $(0,2)$, $(1,-2)$, $(-2,1)$ \\
10 & 2 & 1 & 1 & $(0,2)$, $(-2,1)$, $(2,-2)$ \\
11 & 2 & 1 & 2 & $(0,2)$, $(0,3)$, $(4,0)$ \\
12 & 2 & 1 & 4 & $(-1,1)$, $(0,3)$, $(4,0)$ \\
13 & 2 & 1 & 4 & $(2,-1)$, $(0,3)$, $(3,-1)$ \\
14 & 2 & 1 & 1 & $(0,2)$, $(-2,1)$, $(3,-1)$ \\
15 & 2 & 1 & 12 & $(-1,2)$, $(4,0)$, $(1,3)$ \\
16 & 2 & 1 & 6 & $(1,-2)$, $(-1,2)$, $(3,-1)$ \\
17 & 2 & 1 & 13 & $(0,2)$, $(-2,1)$, $(4,0)$ \\
18 & 2 & 1 & 12 & $(-1,0)$, $(-1,2)$, $(4,0)$ \\
19 & 2 & 1 & 4 & $(1,-2)$, $(-1,2)$, $(4,0)$ \\
20 & 2 & 1 & 12 & $(-1,1)$, $(-2,1)$, $(-1,2)$, $(4,0)$ \\
21 & 2 & 1 & 4 & $(-2,1)$, $(2,-2)$, $(1,3)$ \\
22 & 2 & 1 & 4 & $(1,-2)$, $(-2,1)$, $(1,3)$ \\
23 & 4 & 0 & 2 & $(1,1)$, $(2,-1)$ \\
24 & 4 & 0 & 4 & $(1,-1)$, $(2,-1)$, $(2,1)$ \\
25 & 4 & 0 & 12 & $(1,0)$, $(1,1)$, $(2,-2)$ \\
26 & 3 & 1 & 18 & $(0,1)$ \\
27 & 3 & 1 & 6 & $(0,2)$ \\
28 & 3 & 1 & 6 & $(1,0)$, $(0,2)$ \\
29 & 3 & 1 & 15 & $(0,1)$, $(0,2)$ \\
30 & 3 & 1 & 1 & $(-1,1)$, $(0,2)$ \\
31 & 3 & 1 & 12 & $(0,1)$, $(-1,1)$, $(0,2)$ \\
32 & 3 & 1 & 4 & $(1,2)$ \\
33 & 3 & 1 & 12 & $(-1,1)$, $(0,2)$, $(1,2)$ \\
34 & 3 & 1 & 6 & $(1,0)$, $(1,3)$ \\
35 & 2 & 2 & 8 & $(1,0)$, $(3,0)$ \\
36 & 2 & 2 & 4 & $(1,0)$, $(3,0)$, $(2,-2)$ \\
37 & 2 & 2 & 2 & $(3,0)$, $(0,3)$, $(0,4)$ \\